\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Rationality from several decomposition groups},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Rationality from several decomposition groups}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a simultaneous definition of rational tuples
in certain localised totally real rings.
For each of \(r\) inverted primes a norm-one equation
forces the digits of a shared tuple into a fixed field.
A common quotient and a correction at the last prime
give \(2r+1\) witnesses when the subgroups generate
the full Galois group.
At the primes five and seven the construction works
throughout a noncyclic tower.
We also bound the number of scales at which three
translates of a nonrational element can all be units.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
Eisentr\"ager, Everest and Shlapentokh~\cite{EES}
studied Diophantine problems over complementary
subrings of number fields. Koymans and Pagano~\cite{KP22}
established undecidability for integer rings of number
fields. Here we count witnesses over rings where specified
rational primes are inverted. In the single-prime
construction of the accompanying manuscript~\cite[\S394]{Full56}
one prime had to have a unique extension.

\begin{definition}
Let \(F/\Q\) be totally real and Galois. The subgroup
\(H_p\) fixes every place of \(F\) above \(p\) individually.
\end{definition}
\begin{restated}{th:fields86}
Under the local conditions of Section~\ref{sec:fields86},
if \(H_{p_1},\ldots,H_{p_r}\) generate the Galois group,
\(2r+1\) witnesses define all rational tuples simultaneously.
The transfer of a source representation with \(n\)
witnesses costs \(2r\) further witnesses.
\end{restated}

\begin{figure}[ht]
\centering
\begin{tikzcd}
 & F\arrow[dl,dash]\arrow[dr,dash]&\\
 F^{H_5}\arrow[dr,dash]&& F^{H_7}\arrow[dl,dash]\\
 &\Q&
\end{tikzcd}
\caption{In the tower of Corollary~\ref{cor:fields86}
each circle imposes just one fixed-field condition.
Their intersection is rational.}
\label{fig:circles86}
\end{figure}
At the first layer in Figure~\ref{fig:circles86}, the
two Frobenius elements act on \(\sqrt2,\sqrt3\)
by the signs \((-,-)\) and \((+,-)\).
The simultaneous definition is independent of the
five-witness source used for one application, which draws
on Sun and Xie~\cite{SX}. Section and theorem numbers above
100 refer to~\cite{Full56}, including the multiplier,
odd-index and height arguments used below.

\section[Five witnesses from two decomposition groups]{Combining circle equations at different primes}
\label{sec:fields86}

A single prime in Section~394 had to have only
one extension. We replace this by a generation condition. Each
circle now forces the digits into a possibly large fixed field.
The last circle must also impose a divisibility by the product
of all first ordinates. We choose those ordinates successively
so that only the last pair needs a prescribed correction.

Fix finite sets of rational primes
\(\{p_1,\ldots,p_r\}=T\subseteq S\), with \(r\ge1\).
Write \(R_U=\Z[U^{-1}]\) for \(U\subseteq S\).
Consider finite totally real Galois fields \(F/\Q\).
Let \(H_i\) consist of the automorphisms preserving
\emph{each} place above \(p_i\). In an abelian extension this
is the decomposition group. Require
\[
             \langle H_1,\ldots,H_r\rangle=\operatorname{Gal}(F/\Q).
\]
Suppose a fixed prime \(l>8\) divides no ramification index
above \(S\). Fix positive integers \(D_i\) such that
\(-D_i\) is a square in \(\Q_{p_i}\) and is nonsquare
at each completion of \(F\) over \(S\setminus\{p_i\}\).
For instance if every prime of \(S\) is unramified,
one may take \(D_i\) of order one at each of the other
primes and prescribe its negative to be a square unit at
\(p_i\) by Chinese remaindering.

\begin{theorem}\label{th:fields86}
The following assertions hold simultaneously over all rings
\[
       R_T\subseteq R\subseteq\mathcal O_F[S^{-1}]
\]
for all the fields above, and also for directed unions of such
fields with the same data.
\begin{enumerate}
\item For every \(m\ge1\), one integer polynomial with
\(2r+1\) witnesses defines \((R\cap\Q)^m\) on \(R^m\).
Rational arguments admit witnesses in \(R\cap\Q\).
\item Given a polynomial representation over \(R_S\) with
\(n\) witnesses as in Theorem~443.1, including
the optional nonvanishing condition and ordinary integer lifts,
one integer polynomial with \(n+2r\) witnesses represents
the same set on nonnegative integer inputs.
Affirmative inputs admit witnesses in \(R_T\).
\end{enumerate}
The polynomials are effective given the displayed arithmetic
data and the source, independently of the field and ring.
In particular the five-witness input of Theorem~315.3
gives \(5+2r\) witnesses, with its preprint dependence.
\end{theorem}

Thus for two generating decomposition groups we get five
witnesses for simultaneous rationality and nine for a
computably enumerable set. The elliptic construction of
Theorem~443.1 with two subfields uses six
coordinates for the two pairs and their common scale,
including the terminal coordinate, and gives ten witnesses
on the same source. The present bound requires the inversions
in \(T\), but no elliptic rank assumption. When the field
admits a single suitable rank-stable curve, the smaller
counts of Section~431 may apply.

\begin{proof}
Write \(A=\mathcal O_F[S^{-1}]\) and fix a prime
\(q>3\) outside \(S\). For
\[
                  s^2+D_i y^2=1,\qquad s,y\in A,\quad y\in qA,
\]
we have \(y^2\in F^{H_i}\). Indeed extend \(\sigma\in H_i\)
by fixing \(\theta_i=\sqrt{-D_i}\), and put
\(\lambda=s+\theta_i y\). The quotient
\(\sigma\lambda/\lambda\) is a unit. Away from \(S\)
this follows from the norm equation, and over the other
members of \(S\) it follows from nonsplitting. Over \(p_i\)
each place of \(F\) is preserved and its two extensions
are distinguished by the two rational local roots of
\(-D_i\), both fixed. At infinity the quotient has absolute
value one everywhere. As in Lemma~394.3,
its square is one modulo \(q\), hence equals one by the
norm bound. Comparing coefficients gives the assertion.

We give a common construction. For part (ii) keep the
first \(n-1\) witnesses \(\mathbf u\) and hide
\(w=d(e)t_0\) for the last coordinate \(t_0\), using its
monic equation as in Section~443. Write
\(d=d(e)\ne0\). Put \(I=1\) or take the required nonzero
polynomial after substituting \(w/d\) and clearing powers of
\(d\). Use the digits \(\mathbf z=(w,\mathbf u)\).
For part (i) the digits are simply the given arguments,
and \(w=0,d=I=1\), with no hidden source root.
Write \(m\) for the number of digits in either case.

Take a nonvanishing integer polynomial multiplier \(M\)
in the visible input and source coordinates, divisible by
\(q\), such that
\[
           \mu_S(M)>\log2+2\max_j h_0(z_j)
\]
whenever the hidden root belongs to \(F\). Use the totally
real multiplier in Section~431 with exponent
\(l\), and the monic root bound. With visible \(A_i,X_i\) put
\[
 \begin{split}
    Y_i&=M I A_i,\\
    b_i&=1+2\sum_{j=1}^m z_j Y_i^{2j}-2 X_iY_i^{2m+2},
               \qquad B=\prod_{i=1}^r Y_i .
 \end{split}
\]
Hide the \(2r\) square roots of \(1-D_iY_i^2\) and
\(1-D_iY_i^2 b_i^2\). Write \(s_1,\ldots,s_j\) for these
roots together with the hidden source root when present.
Take \(P=\prod_{p\in S}p\), \(c_1=1+4(Pd)^2\),
\(c_2=2c_1-1\) and \(G(x)=(1+c_1x)(1+c_2x)\).
With the last visible coordinate \(Z\) take the determinant
of multiplication by
\[
        d^2\left[B\left(Z-\sum_{a=1}^j L^a s_a\right)
                               -G(X_r+w/d)\right]
\]
in the successive monic algebra. This is one integer
polynomial. As in Section~443 the determinant
vanishes exactly when a branch over the algebraic closure
makes this expression zero, including at specialisations with
multiple roots.

On any such branch \(B\ne0\), since otherwise
\(d X_r+w=-d/c_i\) for some \(i\), impossible at a prime
of \(c_i\) outside \(S\) by monicity and coprimality.
Choose \(L\) as a sufficiently large power of the totally
real multiplier on all visible entries except \(Z\).
All hidden entries and \(G(X_r+w/d)/B\) have heights bounded
by an effective constant times one plus the sum of these
visible heights, independently of \(L\). Subtracting
a conjugate expression over \(F\) changing a hidden entry
would give a nonzero polynomial in \(L\) with coefficients
of the same height bound up to a fixed multiplier. The
polynomial root bound contradicts the choice of \(L\).
Thus all hidden entries lie in \(F\) and by monicity in \(A\).
The quotient belongs to \(A\) as well. A pole of \(w/d\)
outside \(S\) would give a pole in both factors of \(G\),
so \(w/d\in A\).

Apply the first paragraph to \(Y_i,Y_i b_i\). Both squares
are fixed by \(H_i\), and so is \(b_i\) since its square
is fixed and \(b_i\equiv1\bmod q\). For \(\sigma\in H_i\)
subtract the two expressions for \(b_i\). After division
by \(2Y_i^2\), the first digit difference is divisible by
\(Y_i^2\) in \(A\). A nonzero difference would have height
at least \(2\mu_S(M)\) and at most \(2h_0(z_1)+\log2\).
Cancel this difference and continue. Every digit is fixed
by every \(H_i\), hence is rational. In part (ii) we have
recovered the source over \(R_S\), including \(I\ne0\).

For the converse work over \(R_T\) in part (ii) and over
\(R\cap\Q=R_{S'}\), \(T\subseteq S'\subseteq S\), in
part (i). Call this rational ring \(R_0\).
Use the nontorsion norm-one elements in
\(\Z[1/p_i][\theta_i]\) of Section~394.
Choose the first ordinates \(Y_i\ne0\) by powering these
elements, requiring in \(R_0\)
\[
                   2 M I\prod_{h<i} Y_h\mid Y_i .
\]
Indeed it suffices to take a power which is one modulo
the numerator of the indicated nonzero element, with
the inverted primes removed. This gives the required
\(A_i\). Crucially \(B\mid Y_r^2\) in \(R_0\).
Choose \(X_*\in R_0\) with \(G(X_*+w/d)\equiv0\bmod B\)
by lifting the factor of unit slope at each prime.
Here \(w/d\in R_0\) by the choice of source lifts.

For the second ordinate take an odd power of the first
circle point. Its ordinate divided by \(Y_i\) can attain
every odd class modulo \(Y_i^{2m+6}\) in \(R_0\), with no
parity restriction if two is inverted. This is the
odd-index calculation in Section~394, applied
at the noninverted primes of \(Y_i\). In the formula for
\(b_i\) prescribe the class obtained by taking \(X_i=0\)
for \(i<r\) and \(X_r=X_*\) for the last pair.
Solving for the actual \(X_i\) puts each in \(R_0\) and
\(X_r-X_*\in Y_r^4 R_0/2\subseteq B R_0\), since
\(2\mid Y_r\). Thus the quotient is integral in \(R_0\).
The two circle traces for each pair and that quotient
supply \(Z\). The count is \(2r+1\) in (i) and
\(n-1+2r+1\) in (ii). Finite tuples and their recovered
roots suffice for passage to directed unions, by first
applying the finite argument in a layer containing the
visible data. The degree preparation for the five-variable
input is that of Theorem~388.2.
\end{proof}

\begin{corollary}\label{cor:fields86}
Let
\[
 F_\infty=\bigcup_{a\ge3}
 \Q(\zeta_{2^a}+\zeta_{2^a}^{-1},\sqrt3).
\]
Over every ring between \(\Z[1/35]\) and
\(\mathcal O_{F_\infty}[1/35]\), five witnesses define
simultaneous rationality. With the input of
Theorem~315.3, nine witnesses represent each
computably enumerable set. Both constructions are uniform.
\end{corollary}

\begin{proof}
Take \(p_1=5,p_2=7,D_1=14,D_2=5,l=11\).
The two negatives are squares at their own primes and
have odd order at the other prime, which is unramified.
The quadratic field generated by \(\sqrt3\) is disjoint
from the cyclotomic tower by ramification at three.
Each layer has group \(C_{2^{a-2}}\times C_2\).
The first factor is generated by five modulo sign,
as follows by successive squaring from \(v_2(5^2-1)=3\).
On the first quadratic layer \(\Q(\sqrt2,\sqrt3)\) the
Frobenius signs at five and seven are respectively
\((-,-)\) and \((+,-)\). These generate modulo doubles,
hence generate the whole finite abelian two-group.
Neither prime alone has a unique extension to this layer.
\end{proof}

For example, the circle points
\((11/25,6/25)\) and \((2/7,3/7)\) have the required
denominator primes. Doubling the second gives ordinate
\(12/49\), divisible by twice the first ordinate in
\(\Z[1/35]\). The script \path{verification86/fields86.py}
checks the generation on small layers, the common quotient
on these ordinates and the odd-index permutations at finite
precision. It does not test a universal representation.

\subsection{Detecting rationality by three translates at each scale}
\label{sec:rational86}

A set of inverted primes can be infinite in the next lemma.
A prime having only one extension contributes no rank to
the group of quotients of a unit by its conjugate. We use
this fact before applying a quantitative unit equation.

\begin{lemma}\label{lem:rational86}
Let \(K\) be a number field of degree at most \(d\).
Let \(S\) be any set of rational primes, all but at most
\(b\) of which have exactly one place in \(K\).
Put \(A=\mathcal O_K[S^{-1}]\) and
\[
    R=(b+1)(d-1),\qquad
    N=3^{30^{15}(3R+1)}+186.
\]
For every \(x\in K\setminus\Q\) there are at most \(N\)
distinct nonzero rational numbers \(m\) for which
\[
                    x-m,\quad x-2m,\quad x-4m
                             \quad\text{all belong to }A^\times.
\]
The bound is independent of \(K,S,x\). No residue condition
on \(x\) is required. The same implication applies to unit
tests in any unital subring of \(A\) when the displayed
differences belong to that subring.
\end{lemma}

\begin{proof}
Choose an embedding \(\sigma:K\longrightarrow\overline\Q\)
such that \(y=\sigma x\ne x\). Let \(S_0\subseteq S\)
consist of the primes with more than one place in \(K\).
The image
\[
      \Gamma=\{u/\sigma u:u\in A^\times\}
                   \subseteq\overline\Q^\times
\]
has rank at most \(R\). Indeed, writing \(h=[K:\Q]\),
the element \(u^h/\operatorname{Norm}_{K/\Q}(u)\) is a unit
outside \(S_0\). At the sole place over \(p\in S\setminus S_0\)
this follows from \(e_p f_p=h\), and it is immediate away
from \(S\). Thus \(\{g^h:g\in\Gamma\}\) is contained in the image of
the \(S_0\)-unit group under the same homomorphism. Its
kernel there contains the rational \(S_0\)-units of rank
\(|S_0|\). The unit theorem gives the asserted bound
\(h-1+(h-1)|S_0|\le R\), including for infinite \(S\).

Write \((a_1,a_2,a_3)=(1,2,4)\),
\((c_1,c_2,c_3)=(-2,3,-1)\), and put
\[
           u_i(m)=\frac{x-a_i m}{y-a_i m}.
\]
All denominators and numerators are nonzero for rational
\(m\), and none of the three functions takes the value one
there. Since \(\sum_i c_i=\sum_i c_i a_i=0\), we have
\[
    \sum_i\frac{c_i}{u_i-1}
            =\sum_i\frac{c_i(y-a_i m)}{x-y}=0 .
\]
Clearing the three factors gives a sum of six terms
\begin{equation}\label{eq:rational86}
                \sum_{i=1}^3 c_i (u_i+u_j u_k)=0,
                  \qquad \{j,k\}=\{1,2,3\}\setminus\{i\}.
\end{equation}

No nonempty proper subsum vanishes identically in \(m\).
In fact at infinity all \(u_i\) have value one. A vanishing
subsum would therefore use each coefficient once, since
\(-2r_1+3r_2-r_3=0\) with \(0\le r_i\le2\) integral
requires \(r_1=r_2=r_3\).
The all-linear choice is impossible because
\[
        \sum_i c_i u_i=(x-y)\sum_i\frac{c_i}{y-a_i m}
            =\frac{-6(x-y)m^2}{\prod_i(y-a_i m)} .
\]
A choice with two linear terms, say
\(c_i u_i+c_j u_j+c_k u_i u_j\), after division by
\(u_i u_j\) and removal of the nonzero factor \(y-x\),
would give
\[
                \frac{c_i}{x-a_j m}+\frac{c_j}{x-a_i m}=0 .
\]
The numerator has nonzero constant term \(-c_k x\).
The other choices follow by taking complements in
\eqref{eq:rational86}. Each of the \(2^6-2\) proper nonempty
subsums has numerator of degree at most three after
multiplication by \(\prod_i(y-a_i m)\). At most \(186\)
scales can therefore give any such vanishing.

For a remaining scale satisfying the unit tests, all three
\(u_i\) lie in \(\Gamma\). Divide \eqref{eq:rational86}
by \(-c_2u_2\), moving that term to the right.
The five monomial ratios lie in the image of \(\Gamma^3\)
under a fixed monomial homomorphism into
\((\overline\Q^\times)^5\), hence in a group of rank at
most \(3R\). Here \(\Gamma^3\) denotes the direct product.
The coefficients are fixed and the solution is nondegenerate.
Theorem~1.1 of J.-H. Evertse, H.~P. Schlickewei and
W.~M. Schmidt,
\href{https://arxiv.org/pdf/math/0409604\#page=2}{Linear
equations in variables which lie in a multiplicative group},
\emph{Annals of Mathematics} \textbf{155} (2002), 807--836,
bounds their number by \(\exp(30^{15}(3R+1))\).
One of the five ratios is \(u_1u_2/u_2=u_1\).
As \(x\ne y\), this is injective in \(m\). The integer
bound in the statement follows from \(\exp(1)<3\).
\end{proof}

For example, for a nonzero integer \(M\) it suffices to
require the \(N+3\) elements
\[
                     x-2^j M\qquad(0\le j\le N+2)
\]
to be units. These include the triples for the \(N+1\)
scales \(2^j M\), \(0\le j\le N\). One equation asserting
that their product has an inverse enforces rationality.
This is a necessary condition on solutions of the unit
tests. It does not assert that every rational input passes
them.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}